\documentclass[11pt]{article}
\usepackage[margin=0.86in]{geometry}
\usepackage{amsmath,amssymb,hyperref}
\hypersetup{hidelinks}
\title{Exact identification and finite-data obstructions for spherical transmission}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\\small \href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\\\small ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}}
\date{December 2026\\Public manuscript; not submitted}
\begin{document}
\maketitle
\begin{abstract}
In a calibrated static spherical shell class with a common Schwarzschild exterior, exact scalar monopole and dipole transmission intensities on positive open bands determine the metric, although finite-band intensity errors control the lapse by no uniform H\"older modulus on a small physical $C^s$ class and by no uniform logarithmic modulus with exponent $p>s$. At any $n$ preselected positive frequencies we construct a pair of smooth physical shells with exactly identical dipole intensities and the same complete monopole channel, with lapse separation at least a constant times $(n+1)^{-s}$. We do not prove a matching recovery rate or address adaptive sampling.
\end{abstract}

\section{Calibrated model and results}
In the exterior-anchored tortoise coordinate $x$, take
\[
 ds^2=A(x)(-dt^2+dx^2)+r(x)^2d\Omega^2,\qquad A>0,\quad r'>0 .
\]
The time and tortoise origin are fixed by the known positive-mass outer Schwarzschild geometry. We compare real, smooth metrics with the same right exterior starting at a fixed matching position and an exponential horizon tail on the left; the lower-bound constructions moreover keep the same two vacuum ends. For a scalar partial wave the potential is
\[
 V_\ell=r''/r+\ell(\ell+1)A/r^2,\qquad \ell=0,1.
\]
We assume $V_0,V_1\ge0$ for uniqueness; this is not deduced from an unspecified matter condition. The transmission $T_\ell$ is normalized by unit-amplitude Jost waves at both ends and its intensity is $I_\ell=|T_\ell|^2$. For noise, take a fixed compact positive-frequency interval $K$ with nonempty interior and the maximum over both channels and $K$ of the complex amplitude difference or, separately, of the real intensity difference. Lapse errors are compared at the same invariant area radius and common Killing-clock normalization. The perturbed families below have identical $r(x)$, so the supremum in that invariant radius equals the supremum in $x$.

\begin{enumerate}
\item \textbf{Exact data.} Each intensity on any positive-frequency set with a positive accumulation point determines that channel's potential. Combining both channels determines the metric on the given line, including arbitrary radial pressure within the potential hypotheses.
\item \textbf{Noise.} In any sufficiently small fixed $C^s$ neighborhood, $s\ge2$ integer, of the physical baseline constructed in Section~\ref{sec:baseline}, no uniform H\"older lapse estimate and no logarithmic estimate with exponent $p>s$ hold on $K$, even in the complex-amplitude norm. These are obstructions, not upper bounds.
\item \textbf{Finite samples.} On the same baseline class, for every set of $n$ preselected positive frequencies there are admissible smooth metrics with identical dipole intensities at all sample points and identical full monopole data, whose lapse difference is at least $c(n+1)^{-s}$. This gives a noiseless nonadaptive minimax lower bound. We do not require the points to lie in a particular band.
\end{enumerate}

\section{Analyticity of the known exterior}
Fix the common positive mass $M$ and exterior calibration. Only on this exterior, the tortoise coordinate is $z=r+2M\log(r/(2M)-1)+c$ with fixed real $c$. In an acute sector $|\arg z|<\theta_0<\pi/2$ and for large enough $|z|$, the map
\[
 r\longmapsto z-c-2M\log(r/(2M)-1)
\]
is a contraction on a disk of radius $C\log|z|$ about $z$ for suitable fixed $C$. The principal logarithm is analytic there; its derivative in the map is $O(|z|^{-1})$. Iteration starting from $r=z$ converges locally uniformly to a holomorphic inverse. It agrees with the physical inverse on the large real ray. The common exterior potential
\[
 V_\ell(z)=\left(1-\frac{2M}{r(z)}\right)
   \left(\frac{\ell(\ell+1)}{r(z)^2}+\frac{2M}{r(z)^3}\right)
\]
is therefore analytic and $O(|z|^{-2})$ in that sector for $\ell=0,1$. No analyticity of the shell is assumed. For related complex-radial methods and the negative-imaginary-frequency cut, see \href{https://arxiv.org/abs/1112.2695}{Casals and Ottewill} and their \href{https://arxiv.org/abs/1509.04702}{small-frequency analysis}.

\section{Transmission analyticity across the positive axis}
Fix any $k_0>0$, a contour angle $0<\theta<\theta_0$, and a small symmetric complex disc $U$ about $k_0$ such that $\Im(k e^{i\theta})>0$ for $k\in U$. For start $z$ near a sufficiently large point on the real exterior use the ray $z+e^{i\theta}[0,\infty)$. The outgoing quotient $m_+(z,k)$ solves the Volterra equation
\[
 m_+(z,k)=1+
 \int_{z+e^{i\theta}[0,\infty)}
 \frac{e^{2ik(y-z)}-1}{2ik}\,V_\ell(y)m_+(y,k)\,dy.
\]
In ordered iterates, the kernel is uniformly bounded for $k$ in every compact subdisc and the integral of $|V_\ell|$ along the ray is $O(1/\Re z)$. The factorial iteration bound gives locally uniform convergence and joint analyticity in start and frequency after writing each path coordinate as $z+e^{i\theta}s$. Along each ray the translated-start quotient solves the ordinary Volterra equation on the remaining ray. Differentiation proves that $g(z,k)=e^{ikz}m_+(z,k)$ obeys the radial Schr\"odinger equation. The complex derivative also gives the equation along real starts. Along that real ray $m_+=1+O(1/z)$ and its derivative is $O(1/z)$ by a fixed-radius Cauchy estimate. For $\Im k>0$ in $U$ the resulting $g$ is the physical outgoing solution: its Wronskian with the physical Jost solution vanishes at infinity and their leading normalization agrees. Boundary continuity identifies the positive-real solution as well.

The left Jost Cauchy data are holomorphic near $k_0$ because the horizon potential decays exponentially. On a fixed left half-line the kernel at $\Im k\ge-\delta$ is controlled by an integrable exponential weight if $2\delta$ is smaller than the potential decay rate. Transport across the remaining finite real interval preserves analytic dependence on $k$ even for smooth nonanalytic coefficients in $x$. At real positive $k$, the two outgoing currents have opposite signs; hence the transmission Wronskian cannot vanish. It remains nonzero after shrinking $U$. Consequently $t_\ell(k)$ extends holomorphically through $k_0$, and $t_\ell(k)\overline{t_\ell(\bar k)}$ is holomorphic in the symmetric disc. Its restriction is the actual transmission intensity.

\section{From full intensity to complex transmission}
\subsection{Monopole}
Let \(f_j(x,k)\) be left Jost solutions normalized by \(e^{-ikx}\);
\(g(x,k)\) is the common right Jost solution normalized by \(e^{ikx}\).
Set \(W_j(k)=W(f_j,g)\) and \(a_j=W_j/(2ik)=1/T_j(k)\).
The first moment of each \(V_j\) is finite: the right scalar monopole tail
is \(O(x^{-3})\) and the left tail is exponential. At the matching point
the modified Jost functions use Volterra kernels of the form
\((e^{2ikt}-1)/(2ik)\) with \(t\ge0\). For \(\operatorname{Im} k\ge0\)
their bounds by \(t\) at threshold and \(1/|k|\) at infinity give
continuity of \(W_j\) near zero and \(a_j=1+O(1/|k|)\) uniformly at
upper-half-plane infinity. Position differentiation uses the bounded
exponential kernel. If \(W_j\) vanished in the open upper half-plane,
\(k^2\) would be a bound-state eigenvalue of a self-adjoint nonnegative
operator, impossible there. At nonzero real \(k\), the conserved flux
excludes a nonzero solution outgoing at both ends. At \(k=0\), a zero
Wronskian would give a nonzero solution bounded at both ends, with
vanishing derivatives at the ends. Integration by parts on exhausting
intervals would force both its gradient and \(V_j^{1/2}\) times the solution
to vanish, impossible with the nontrivial exterior.

The ratio \(W_1/W_2\) is thus nonvanishing and holomorphic on the open
upper half-plane, continuous and nonzero at the real boundary including
zero, and approaches \(1\) uniformly at infinity. The hypothesis and
reality give boundary modulus one on the real rays and at zero by
continuity. The maximum modulus principle on large half-disks,
applied to the ratio and its reciprocal, gives unit modulus throughout.
The constant is \(1\) by the normalization at infinity.

\subsection{Dipole threshold normalization}
On the common right tail,
\(V_1(x)=2/x^2+U(x)\) with \(U(x)=O(x^{-3}\log x)\), by expanding
\(r=x-2M\log x+O(1)\) in the Schwarzschild potential.
Thus \(U\), but not \(V_1\), has an absolute first moment.
For the reference \(2/x^2\), take
\(p(x,k)=e^{ikx}(1+i/(kx))\); the Wronskian with \(p(x,-k)\) has
absolute magnitude \(2|k|\). Form the outgoing Volterra kernel
\(K(x,y;k)\) from the antisymmetric product of these two solutions
divided by their Wronskian. The equation for the ratio \(g/p\) of
the perturbed right Jost solution uses the kernel
\(G(x,y;k)=K(x,y;k)p(y,k)/p(x,k)\), times \(U(y)\).
For \(X\le x\le y\) and \({\rm Im}\,k\ge0\), we claim \(|G|\le Cy\).

If \(|k|y\ge1\), the terms after division and multiplication involve
\[ p(y,k)p(y,-k) \qquad\textrm{and}\qquad p(y,k)^2p(x,-k)/p(x,k). \]
Both are bounded
since \(|1-i/(kx)|\le |1+i/(kx)|\) and the exponential factors in
the second have modulus \(e^{-2{\rm Im}(k)(y-x)}\).
Then \(1/|k|\le y\). If \(|k|y\le1\), put
\(P=(-ik)p=e^{ikx}(1/x-ik)\). Its even part is \(O(1/x)\)
and its odd part divided by \(ik^3\) is \(O(x^2)\), by the Taylor
cancellation of the linear term. The antisymmetric products cancel
the full order-\(k^3\) denominator after this rescaling; hence
\(|K|\le Cy^2/x\), and \(|p(y,k)/p(x,k)|\le Cx/y\).
Both bounds are uniform in the upper closed half-plane; the kernel has
a pointwise threshold limit.

The Volterra series is dominated by the exponential series of
\(C\int_x^\infty y|U(y)|\,dy\). It follows that \((-ik)g(x,k)\)
converges at threshold to a real zero-energy solution \(h(x)\sim1/x\).
The limit of the derivative at a fixed point follows from the solution
values at two nearby points: the smooth ODE fundamental solution with
initial values \((0,1)\) at the first point is nonzero at the second
for sufficiently short positive distance. Continuous ODE transfer
then gives both threshold data at the matching point.

\subsection{Application at the dipole threshold}
For each comparison potential the left Jost function \(f_j\) is analytic
near zero by its exponential tail. Thus
\((-ik)W(f_j,g)\to W(f_j(0),h)\ne0\); vanishing would give a bounded
zero-energy solution with vanishing derivative at both ends, excluded
by the nonnegative energy integral. Therefore \(W(f_1,g)/W(f_2,g)\)
is continuous and nonzero at zero. Away from zero the standard \(L^1\)
Volterra bound gives approach to one at upper-half-plane infinity;
positivity excludes zeros in the upper half-plane and real flux
excludes them on the nonzero real line. Equality of intensity gives
unit boundary modulus for the ratio and its reciprocal. The
maximum modulus principle then gives identical complex transmission.

\section{The branch jump fixes the missing left data}
The two components of the difference
\((f_1-f_2,\partial_x f_1-\partial_x f_2)|_{x=a}\) are single-valued
holomorphic in a disk about \(k=0\). The same left Volterra equation
continues there because each exponential tail dominates the possible
factor \(e^{2|\operatorname{Im} k|t}\) on a sufficiently small disk.
The two decay rates need not coincide. Equality of the transmission
sets \(W(f_1-f_2,g)=0\) above the real axis, and the identity continues in
the disk with the negative imaginary ray removed.

For these Schwarzschild scalar monopole and dipole modes, the two lateral right Jost
solutions \(g_-,g_+\) at \(k=-i\sigma\), \(\sigma>0\), obey
\[
 W(g_-,g_+)=-2i\sigma q_\ell(\sigma),\qquad
 q_\ell(\sigma)=2\pi(-1)^\ell(2M\sigma)+o(\sigma)
\]
in the convention of Casals and Ottewill (arXiv:1509.04702,
Eqs.\ (2.20), (5.13) for the dipole and (5.19) for the monopole). A common shift of the tortoise origin does not
destroy independence. Thus the Wronskian is nonzero for all sufficiently
small positive \(\sigma\). In particular the two lateral logarithmic
derivatives cannot be identical where their denominators are nonzero.
More directly, the same single-valued left difference has zero Wronskian
with each independent right branch and therefore has both components
zero on the ray segment. The identity theorem gives equality of the
left Cauchy data near zero. This argument uses local analytic continuation,
not a claim of global meromorphy of the left solutions. It bypasses any
logarithmic-derivative denominator zeros. Analytic continuation in the
upper half-plane then gives the same left Weyl data; equivalently one
recovers the same exterior complex reflection at the real frequencies.

Reflect the left half-line about the regular matching endpoint. The
boundary ratio of decaying left solutions is the Weyl function there
(up to the reflected derivative sign). The endpoint at infinity is
limit point for these real decaying potentials; the common Weyl
function determines the left potential by \href{https://arxiv.org/abs/math/9906118}{Simon}.
The right potential was known.

\section{Geometry and the monopole obstruction}
On a connected positive frequency ray, positive-axis analyticity propagates equality on the given sets to the full ray; the two previous sections then apply independently for each channel. Writing \(ds^2=A(x)(-dt^2+dx^2)+r(x)^2d\Omega^2\) gives
\(V_\ell=r''/r+\ell(\ell+1)A/r^2\).
The exterior fixes the initial \(r,r'\); \(V_0\) determines \(r\),
and \(V_1-V_0\) fixes \(A=r^2(V_1-V_0)/2\). This identifies the
metric and Einstein stresses without requiring zero radial pressure.
In contrast, fix \(r\) and vary \(A\) by \(A e^{2\epsilon b}\)
with nonzero smooth \(b\) supported on a compact part of the shell where
the dominant energy inequalities are strict. The metric and stress
change continuously in the required derivatives, so strict dominance
survives for small \(\epsilon\); the two vacuum ends and \(V_0\) are
unaltered. The normalized Killing norm at the same areal radius changes.
Even exact complex monopole data therefore cannot recover arbitrary
anisotropic matter in this class. The counterexample does not apply
to the fixed zero-radial-pressure model.

\section{Physical baseline and finite-band perturbations}\label{sec:baseline}
In the areal coordinate take $f=1-2m(r)/r$ and $m=1+\varepsilon \int_{-\infty}^r\rho_*(u)\,du$, with a nonnegative smooth unit-integral bump in $(8,10)$, constant and positive on a smaller interval. Normalize the lapse $A_0$ at the outer Schwarzschild end and solve $(\log A_0)'_r=2m/[r(r-2m)]$. The radial pressure is zero, the density is $m'_r/(4\pi r^2)$ and the tangential pressure is the density times $m/[2(r-2m)]$. Fix $\varepsilon>0$ small so $m<2$ and $rm'_r\le m$ on the shell. The plateau has strict dominant energy margins. In the anchored tortoise coordinate $dx/dr=(A_0 f)^{-1/2}$ the potential $V_0=r''/r=A_0(2m-rm'_r)/r^3$ is nonnegative, and $V_1=V_0+2A_0/r^2$. The plateau is analytic in both coordinates because $m$ is affine there and $A_0$ and $f$ are strictly positive.

Fix $s\ge2$ integer, $K=[k_0,k_1]\Subset(0,\infty)$ and a real nonzero compactly supported Gevrey-$\sigma$ profile $\chi$ for some $\sigma>1$, with support strictly inside the analytic plateau. For instance rescale $\exp[-(1-y^2)^{-1/(\sigma-1)}]$ on $|y|<1$ and extend by zero. For all large $n$ set $a_n=\kappa n^{-s}$ and
\[
 A_n^\pm=A_0\pm (a_n/2) r^2\chi\cos(nx).
\]
Keep the same $r(x)$ and the same two vacuum ends. For sufficiently small fixed $\kappa$, the pair lies in any prescribed $C^s$ ball and preserves the Einstein-stress margins (small in $C^2$ on the compact support). There is no claim of convergence in $C^s$ with this amplitude. The monopole is unchanged, the dipoles are $V_1\pm a_n\chi\cos(nx)$ and remain nonnegative, and the normalized lapse separation at the same areal coordinate is at least $c a_n$.

\section{Gevrey estimate without a depth penalty}
At positive real frequency $k$, use the first-order Schr\"odinger Cauchy system for the dipole. The baseline fundamental matrix $P(x,k)$ and its inverse are analytic on a common complex neighborhood of the cutoff support; standard analytic ODE estimates are uniform for $k\in K$. Factoring it gives the interaction matrix $\pm a_n B(x,k)\cos(nx)$, with $B=\chi P^{-1} E P$, where $E$ has just its lower-left entry equal to one. There are $C,R>0$ such that $\|\partial_x^j B\|_\infty\le C R^j (j!)^\sigma$; $B$ is extended by zero. Only odd orders $m$ remain when the two Dyson series are subtracted. In each cosine expansion the phase has nonzero total integer frequency because $m$ is odd. Integrations by parts along $D=\sum_{j=1}^m\partial_{x_j}$ preserve the ordered region and encounter no coincidence-boundary terms.

For $N$ integrations, the product derivative obeys
\begin{align*}
 \left\|D^N\prod_{j=1}^m B(x_j,k)\right\|
 &\le C^m R^N N!\!
    \sum_{\alpha_1+\cdots+\alpha_m=N}\prod_j(\alpha_j!)^{\sigma-1}\\
 &\le C^m R^N(N!)^\sigma {N+m-1\choose m-1}
 \le (2C)^m(2R)^N(N!)^\sigma .
\end{align*}
Here the matrix product retains its Dyson order. The integral volume inside the support interval $J$ is at most $|J|^m/m!$. The $2^{-m}$ cosine weight offsets the number of phases. The resulting bound for the complete transfer difference is $C_1 a_n (2R/n)^N(N!)^\sigma$, after summing the ordered depths, uniformly in $K$. Taking $N=\lfloor(n/(4R))^{1/\sigma}\rfloor$ and using $N!\le N^N$ shows that the difference is at most $C_2 a_n\exp[-c n^{1/\sigma}]$.

\section{Metric obstruction}
On the compact positive band the Jost data outside the perturbation are common and bounded. Real flux implies $|W(k)|\ge2k$ for the transmission denominator. The measured distance $d_n$ between the two complex transmissions (or between their intensities), in the maximum norm over both channels and $K$, is thus bounded by $C_3 a_n\exp[-c n^{1/\sigma}]$. For a proposed modulus $C[\log(C_0/d)]^{-p}$ with $p>s$, choose $1<\sigma<p/s$. The amplitude and intensity distances are distinct, but $\bigl||T|^2-|S|^2\bigr|\le 2|T-S|$ for the present unit-flux bound $|T|,|S|\le1$. Thus the same upper bound, up to a factor two, holds for either data distance. Every positive-power estimate fails by the same exponentially small distance and algebraic lapse separation. At positive $d_n$ the proposed logarithmic modulus is $O(n^{-p/\sigma})=o(n^{-s})$, contradicting the lapse separation. If $d_n=0$, the zero-data value of the proposed modulus already contradicts that separation. Constants are allowed to depend on the chosen cutoff, $s$ and the band.

The obstruction is compatible with exact open-band uniqueness and does not decide the exponent $p=s$. The general exponential-instability mechanism for energy-interval scattering has a precedent in \href{https://arxiv.org/abs/1012.5526}{Isaev's three-dimensional potential problem}; the present construction preserves the specified physical shell constraints and keeps the monopole exactly fixed. No priority or matching upper bound is asserted.

\section{Exact ambiguity at any fixed finite set of samples}
Fix a closed interval strictly inside the same physical plateau and choose
$n+1$ disjoint subintervals of width $h=c_0/(n+1)$ there, with $h\le1$.
Let $\varphi$ be a fixed real smooth bump supported inside $(0,1)$ of
sup norm one. Use the profiles
\[
 A_u(x)=A_0(x)+a h^s\sum_{j=1}^{n+1}u_j\varphi((x-x_j)/h),
 \qquad \|u\|_\infty\le1.
\]
Disjoint supports imply a uniform $C^s$ bound of size $O(a)$,
including $C^2$ for the dominant energy condition. Choose $a>0$
independent of $n$ within the prescribed physical neighborhood. The
fixed geometry $r(x)$ makes $V_0$ exactly invariant; the changed
$V_1$ remains nonnegative. Neither tail nor its normalization is
altered. At any real $k>0$ the Cauchy transfer across the compact
interval depends continuously on $u$ by the first-order integral
equation, and the flux denominator is nonzero, so each intensity is
continuous. This requires only pointwise continuity at the chosen
frequencies, not a uniform estimate at threshold.

The cube boundary $\|u\|_\infty=1$ is the odd homeomorphic image
of $S^n$ by radial normalization in the sup norm.
\href{https://doi.org/10.4064/fm-20-1-177-190}{Borsuk--Ulam}
applied to the vector of $n$ real intensity samples gives equal data
at two antipodes. At a bump with $|u_j|=1$ their calibrated lapse
separation is exactly $2ah^s$. Any estimator given this common vector
therefore makes sup-norm error at least $ah^s$ on one profile.
The proof counts real scalar data; $n$ complex samples can instead
be treated as $2n$ real components. The pair can depend on the
preselected frequencies. Finite data cannot be substituted for the
sets with accumulation points in the exact theorem. No adaptive,
randomized, or matching-order claim is made.

\section{Scope}
The branch jump of the calibrated exterior supplies a second
independent right boundary vector after analytic continuation;
it is not a second phase measurement. The two scalar channels
are needed for the metric on the general shell class, whereas the
instability and finite-sampling constructions change only the dipole
through lapse variations with the monopole held fixed. Exact
continuation alone supplies no usable noise modulus. The endpoint
$p=s$ and quantitative reconstruction remain open here.
\paragraph{Relation to earlier shell models.} The calibrated dipole branch-jump argument and uniform Lipschitz stability for a finite-dimensional signed, clamped family were developed in \href{https://hexagonmath.org/2612.06373v1}{L.~Tao, Stable curvature recovery from dipole transmission probabilities in a clamped shell model, Hexagon 2612.06373v1 (2026)}. The present result does not contradict that restricted-family stability: different smooth lapse profiles are allowed, and the exact metric recovery uses both monopole and dipole. A separate strict-dominant-energy dipole-isoscattering construction is given in \href{https://hexagonmath.org/2612.06844v1}{L.~Tao, Dipole isoscattering and calibrated quadrupole readouts of black-hole shells, Hexagon 2612.06844v1 (2026)}; it fixes the dipole rather than the monopole and does not supply the two-channel uniqueness or the finite-sample lower bound here.

\section*{AI usage declaration}
The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work.

\section*{Data availability}
This is a theoretical study. No empirical datasets or computational certificates are required; the proofs are in the manuscript and the complete TeX source is provided.
\end{document}